\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.14in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Quadratic twists and the Agashe--Ribet--Stein discrepancy},
  pdfauthor={Wang Liao},
  pdfsubject={Mathematics: Number Theory}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Area}{Area}

\numberwithin{equation}{section}
\title{Quadratic twists and the Agashe--Ribet--Stein discrepancy}
\author{Wang Liao\\[0.25em]
  \small Peking University\\
  \small \href{mailto:wliao25@stu.pku.edu.cn}{\texttt{wliao25@stu.pku.edu.cn}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(E/\Q\) be an optimal elliptic curve, with congruence number \(r_E\)
and modular degree \(m_E\). For a primitive quadratic character of
conductor \(q\in\{3,4,8\}\), we compare these invariants with those of
the optimal curve \(F\) in the twist isogeny class. If the conductor
\(N\) is unchanged by twisting and \(q^2\mid N\), then \(r_E=r_F\),
and \(m_E/m_F=d/q\) for the degree \(d\) of an explicitly constructed
isogeny, with \(d\mid q^2\). This gives a reduction at \(v_3(N)=5\)
when the optimal curves have different minimal-discriminant ranges.
When twisting lowers the conductor at \(2\), we give a formula for
the induced comparison of differential functionals, retaining the
isogeny factor between the twist and the lower-level optimal curve.
Finally, an exact Fourier-lattice calculation at level \(128\) gives
\(r_E=32\) for each of the four optimal curves; two attain the
Agashe--Ribet--Stein bound at \(2\).
\end{abstract}

\section{Introduction}

Let \(E/\Q\) have conductor \(N\), and suppose that
\(\pi_E:J_0(N)\to E\) is an optimal quotient, meaning that it has
connected kernel. The modular degree \(m_E\) is the degree of the
map \(X_0(N)\to E\) obtained from \(\pi_E\) using the cusp \(\infty\)
as base point. Write \(i_E=\pi_E^\dagger\) for the dual with respect
to the canonical principal polarizations, so that
\(\pi_E i_E=[m_E]\). Let \(f_E\) be the normalized newform of \(E\),
and put \(S_N(\Z)=S_2(\Gamma_0(N),\Z)\), where integrality means
integrality of all Fourier coefficients at \(\infty\). The congruence
number \(r_E\) is the exponent of
\[
 S_N(\Z)/\bigl(\Z f_E\oplus(S_N(\Z)\cap f_E^\perp)\bigr),
\]
where orthogonality is with respect to the Petersson product.
Cojocaru and Kani proved that \(m_E\mid r_E\) \cite[Theorem~1.1]{CK}.
Agashe, Ribet, and Stein conjectured
\cite[Conjecture~2.2]{ARS} that for every prime \(p\),
\begin{equation}\label{eq:ars}
 v_p(r_E/m_E)\le \left\lfloor v_p(N)/2\right\rfloor.
\end{equation}
The preprint \cite{HJ} gives proofs for \(p\ge5\), for \(p=3\) and
\(v_3(N)\le4\), and for \(p=2\) and \(v_2(N)\le3\). Here we study
twisting comparisons and a sharp example, not the full inequality
in any of the remaining conductor ranges.

For an optimal quotient associated to a curve \(G\), write
\(c_G\) for the Manin constant, normalized by
\(\pi_G^*\omega_G=c_G f_G\,dq/q\) for a N\'eron differential
\(\omega_G\). We use the same symbol for a cusp form and the
differential it defines. Projection onto \(\Q f_G\) maps the Fourier
lattice to \(r_G^{-1}\Z f_G\): its kernel is the intersection with
\(f_G^\perp\), and the projected lattice contains \(\Z f_G\) with
index \(r_G\). Since \(i_G^*(f_G)=(m_G/c_G)\omega_G\), this gives
\begin{equation}\label{eq:lattice}
 i_G^* S_{N_G}(\Z_p) = \frac{m_G}{c_G r_G}\,\Z_p\omega_G.
\end{equation}
In particular, \(v_p(c_G r_G/m_G)\le a\) is equivalent to
\(p^a i_G^*S_{N_G}(\Z_p)\subseteq\Z_p\omega_G\). The distinction
between this inclusion and \eqref{eq:ars} disappears when \(c_G\)
is a \(p\)-adic unit.

\section{Twisting at a fixed level}

Let \(\chi\) be a primitive quadratic Dirichlet character of conductor
\(q\in\{3,4,8\}\), and suppose that \(q^2\mid N\). Set
\(K=\Q(\sqrt{\chi(-1)q})\). For \(a\in\Z/q\Z\) the translation
\(\tau_a:z\mapsto z+a/q\) normalizes \(\Gamma_0(N)\). Indeed,
conjugation has integral entries because \(q^2\) divides the lower
left entry and the two diagonal entries are congruent modulo \(q\):
every unit modulo \(q\) equals its inverse. The resulting
automorphism fixes \(\infty\) and acts there by
\(q_{\infty}\mapsto\zeta_q^a q_{\infty}\), where \(q_{\infty}\)
denotes the Fourier parameter. This local description at the rational
cusp determines the Galois action on the automorphism:
\(\sigma(\tau_a)=\tau_{ba}\) if \(\sigma(\zeta_q)=\zeta_q^b\).

On \(J_0(N)\) define \(D=\sum_{a\bmod q}\chi(a)(\tau_a)_*\).
Thus \(D\) is defined over \(K\), and its nontrivial Galois
conjugate over \(\Q\) is \(-D\). The quadratic Gauss sum
\(\mathfrak g=\sum_a\chi(a)\zeta_q^a\) satisfies
\(\mathfrak g^2=\chi(-1)q\). On Fourier expansions,
\begin{equation}\label{eq:gauss}
 D^*g=\mathfrak g\,T_\chi g,\qquad
 T_\chi\Bigl(\sum_n a_nq_{\infty}^n\Bigr)
      =\sum_n\chi(n)a_nq_{\infty}^n .
\end{equation}
Here \(T_\chi\) preserves \(S_N(\Z)\). It is self-adjoint for the
Petersson product: the adjoint of \(\tau_a^*\) is
\(\tau_{-a}^*\), and \(\overline{\mathfrak g}=\chi(-1)\mathfrak g\).
Its square is the projection onto forms supported at indices prime
to \(q\). The same adjoint formula for curve automorphisms gives
\(D^\dagger=\chi(-1)D\) on the Jacobian.

\begin{theorem}\label{thm:same}
For the character \(\chi\) above, suppose \(q^2\mid N\) and let
\(E\) and \(F\) be optimal curves of conductor \(N\) with
\(F\) isogenous to \(E^\chi\).
Then \(r_E=r_F\). There are isogenies
\(\lambda:F\to E^\chi\) and \(\mu:E\to F^\chi\) over \(\Q\)
such that
\begin{equation}\label{eq:degs}
 \deg\lambda\,\deg\mu=q^2,\qquad
 \frac{m_E}{m_F}=\frac{\deg\lambda}{q}.
\end{equation}
\end{theorem}

\begin{proof}
For the prime \(p\) dividing \(q\), both normalized newforms have
\(U_p=0\) because \(p^2\mid N\).
By the good-prime eigenvalue identities and strong multiplicity one,
\(T_\chi f_E=f_F\) and \(T_\chi f_F=f_E\). Thus self-adjointness
sends the orthogonal complement of each form into the orthogonal
complement of the other. Applying \(T_\chi\) to congruences, in
both directions, gives \(r_E=r_F\). Equivalently, the two projections
onto the newform lines have the same denominator on the Fourier
lattice. No assertion of invertibility on all of \(S_N(\Z)\) is needed.

Choose compatible twist isomorphisms \(\psi_E:E\to E^\chi\)
and \(\psi_F:F\to F^\chi\) over \(K\). The composite
\(\psi_E\pi_E D\) is rational, because the nontrivial Galois
element changes the signs of both \(\psi_E\) and \(D\). Its
pullback on differentials is a nonzero multiple of \(f_F\).
Since \(\ker\pi_F\) is connected and we are in characteristic zero,
the composite vanishes on that kernel. It factors as
\(\lambda\pi_F=\psi_E\pi_E D\). Interchanging \(E,F\) gives
\(\mu\pi_E=\psi_F\pi_F D\). Naturality of the twist, followed by
\eqref{eq:gauss}, gives
\[
 \lambda^\chi\mu\pi_E=\pi_E D^2=\chi(-1)q\,\pi_E.
\]
This proves the degree-product identity. Also
\(\pi_E DD^\dagger=q\pi_E\). Composing
\(\lambda\pi_F=\psi_E\pi_E D\) with its polarized dual gives
\([m_F\deg\lambda]=[qm_E]\) on \(E^\chi\), proving the other
identity.
\end{proof}

\begin{corollary}\label{cor:three}
Suppose \(v_3(N)=5\), let \(\chi=\varepsilon_{-3}\), and let \(F\)
be the optimal curve in the isogeny class of \(E^\chi\). Assume
\(v_3(c_E)=v_3(c_F)=0\). If \(\delta_E=v_3(\Delta_E^{\min})\) is
\(11\) or \(13\), then
\[
 v_3(r_E/m_E)\le v_3(r_F/m_F).
\]
If additionally \(E[3]\) is irreducible over \(\Q\), then
\(F\simeq E^\chi\) over \(\Q\), \(\delta_F=\delta_E-6\), and
the inequality improves by one: \(m_E=3m_F\).
\end{corollary}

\begin{proof}
The reduction at \(3\) is wildly potentially good. The quadratic
character is tame at \(3\) and does not change the conductor exponent:
the wild inertia representation is unchanged and has no nonzero
invariants (a nonidentity element of its finite image has determinant
one and cannot have eigenvalue one).
The character is unramified at the other finite primes. Ogg's formula
and the potentially good Kodaira types at \(3\)
\cite[Theorem~3.1]{DD} give \(\delta_E\in\{5,7,11,13\}\).
The twist adds \(6\) to the discriminant valuation modulo \(12\),
so \(\delta_{E^\chi}=\delta_E-6\) in the two high cases.
The isomorphism \(\psi_E\) scales N\'eron differentials by a factor
\(u\) with \(v_3(u)=(\delta_E-\delta_{E^\chi})/12=1/2\).
Writing \(\lambda^*\omega_{E^\chi}=\alpha\omega_F\), the
differential of the factorization in Theorem~\ref{thm:same} gives
\(\alpha c_F=u\mathfrak g c_E\). Thus \(v_3(\alpha)=1\).
The multiplier of the dual isogeny on N\'eron differentials is
integral, and its product with \(\alpha\) is \(\deg\lambda\).
Consequently \(\deg\lambda\) is \(3\) or \(9\). If \(E[3]\) is
irreducible, a degree-three \(\lambda\) would give a rational
degree-three isogeny out of \(E\) by dualizing and twisting. Hence
\(\deg\lambda=9\), and \(\mu\) is an isomorphism. Both claims
follow from \eqref{eq:degs} and equality of the congruence numbers.
\end{proof}

The Manin-constant hypotheses are supplied by
\cite[Theorem~1.1]{CLN}. If both optimal representatives have high
discriminant, applying the corollary in both directions gives equal
modular degrees; it does not reduce this case to low discriminant.
Nor is the literal twist of an optimal curve necessarily optimal:
for example the \(-3\) twist of \(243\mathrm{a}1\) is
\(243\mathrm{a}2\), in the same isogeny class \cite{ECD}.

\section{A comparison when twisting lowers the conductor at two}

Let \(q\in\{4,8\}\) and \(N=q^2M\) with \(M\) odd. Suppose the
literal quadratic twist \(E^\chi\) of an optimal curve \(E\) of
conductor \(N\) has conductor \(N_0=2^{d_0}M<N\). Let \(F\) be the
optimal curve at level \(N_0\) in the isogeny class of \(E^\chi\),
let \(\phi:F\to E^\chi\) be an isogeny over \(\Q\), and write
\[\phi^*\omega_{E^\chi}=\alpha\omega_F,\qquad
  \widehat\phi^*\omega_F=\widehat\alpha\omega_{E^\chi}.\]
Choose \(\psi_E:E\to E^\chi\) over \(K\) and write
\(\psi_E^*\omega_{E^\chi}=u\omega_E\). Put
\(U=u\overline u=|u|^2\in\Q_{>0}\); since the twist conjugation
negates \(u\), this is \(u^2\) or \(-u^2\) according as \(K\) is
real or imaginary. Let \(h:X_0(N)\to X_0(N_0)\) be the degeneracy
map forgetting the excess cyclic level, and use ordinary canonical
trace on generic-fibre differentials.

\begin{proposition}\label{prop:lower}
For \(g\in S_2(\Gamma_0(N),\Q_2)\),
\begin{equation}\label{eq:lower}
 \frac{i_E^*g}{\omega_E} =
 U\,\frac{c_E}{c_F}\frac{\widehat\alpha}{\alpha}\,
 \frac{i_F^*\Tr_h(T_\chi g)}{\omega_F}.
\end{equation}
In particular \(v_2(U)=(\delta_E-\delta_{E^\chi})/6\), where
the discriminant valuations are taken at \(2\).
\end{proposition}

\begin{proof}
Write \(f^\uparrow=h^*f_F\), whose Fourier expansion is that of
\(f_F\). At all primes away from \(N\), \(T_\chi f^\uparrow\)
has the eigenvalues of \(f_E\). It is normalized and the
characteristic-zero eigenspace at level \(N\) is a line, by
newform theory since \(E\) has conductor \(N\). Hence
\(T_\chi f^\uparrow=f_E\) and \(T_\chi f_E=T_\chi^2 f^\uparrow\).
Let \(\langle\ ,\ \rangle_L\) be the unnormalized Petersson
product at level \(L\), linear in its first argument. The
adjoint of pullback along \(h\) is canonical trace. Therefore
\begin{align*}
 \big\langle\Tr_h(T_\chi g),f_F\big\rangle_{N_0}
   &=\langle T_\chi g,f^\uparrow\rangle_N
    =\langle g,f_E\rangle_N .
\end{align*}
In particular the scalar of the \(f_F\) projection of this trace
is the scalar of the \(f_E\) projection of \(g\) multiplied by
\(\|f_E\|_N^2/\|f_F\|_{N_0}^2\). These projection identities over
\(\C\) extend to \(\Q_2\) by rationality.

For an elliptic curve \(G\) with a chosen N\'eron differential,
let \(\Area(G)=\tfrac{i}{2}\int_{G(\C)}\omega_G\wedge
\overline{\omega_G}\). Integration under the modular map gives
\(m_G\Area(G)=4\pi^2 c_G^2\|f_G\|_{N_G}^2\). The isomorphism
and isogeny give
\(\Area(E^\chi)=U\Area(E)\) and
\(\deg\phi\,\Area(E^\chi)=\alpha^2\Area(F)\).
Thus \(\Area(F)/\Area(E)=U\widehat\alpha/\alpha\).
Using \(i_G^*f_G=(m_G/c_G)\omega_G\) yields \eqref{eq:lower}.
Finally the scaling of discriminants by the twelfth power of
the differential multiplier gives the asserted valuation of \(U\).
\end{proof}

For example, if \(2^b i_F^*\Tr_h(T_\chi S_N(\Z_2))\subseteq
\Z_2\omega_F\), then \eqref{eq:lattice} and \eqref{eq:lower} give
\begin{equation}\label{eq:criterion}
 v_2(c_Er_E/m_E)\le b-v_2(U)-v_2(c_E/c_F)
                   +v_2(\alpha/\widehat\alpha).
\end{equation}
The required integrality of the traced lattice is a separate
condition. The comparison does not assert it at any particular depth.

\section{A sharp calculation at level \texorpdfstring{\(128\)}{128}}

\begin{theorem}\label{thm:128}
The four optimal elliptic curves of conductor \(128\), in Cremona
order \(128\mathrm{a}1,128\mathrm{b}1,128\mathrm{c}1,128\mathrm{d}1\),
each have congruence number \(32\). Their modular degrees are
\(4,8,4,8\), respectively. In particular \(128\mathrm{a}1\) and
\(128\mathrm{c}1\) attain \eqref{eq:ars} at \(2\).
\end{theorem}

\begin{proof}
The curve equations and modular degrees are from \cite{ECD}.
The genus formula gives \(\dim S_{128}(\Q)=9\). An ordered basis
consists of \(f_{32\mathrm{a}1}(q_{\infty}^d)\), \(d=1,2,4\),
then \(f_{64\mathrm{a}1}(q_{\infty}^d)\), \(d=1,2\), and the four
level-\(128\) newforms in the order of the theorem. These are
independent by the old/new decomposition, and the count gives
a basis. For each underlying curve the model is
\(y^2=x^3+A_2x^2+A_4x+A_6\), with coefficients as follows:
\[
\begin{array}{c|rrr}
 & A_2&A_4&A_6\\\hline
32\mathrm{a}1 &0&4&0\\
64\mathrm{a}1 &0&-4&0\\
128\mathrm{a}1&1&1&1\\
128\mathrm{b}1&1&3&-5\\
128\mathrm{c}1&-1&1&-1\\
128\mathrm{d}1&-1&3&5
\end{array}
\]
Form the \(9\)-by-\(32\) matrix \(A\) whose rows give the first
\(32\) Fourier coefficients of the ordered basis. Its entries can
be obtained by counting points at the odd primes up to \(31\),
using \(U_2=0\) on the six newforms, and by the usual multiplicative
and prime-power relations. The weight-two Sturm bound is
\(192/6=32\) \cite{Sturm}. Hence the column lattice of \(A\) is
the dual of \(S_{128}(\Z)\) in these coordinates: to check
integrality of a rational cusp form, clear its denominator and
apply the congruence criterion at each prime power in it.

The column Hermite normal form of \(A\) is
\[
\begin{pmatrix}
16&0&0&4&0&8&2&4&1\\
0&4&0&0&1&0&0&0&0\\
0&0&1&0&0&0&0&0&0\\
0&0&0&4&0&0&2&0&1\\
0&0&0&0&1&0&0&0&0\\
0&0&0&0&0&16&4&4&1\\
0&0&0&0&0&0&4&0&1\\
0&0&0&0&0&0&0&4&1\\
0&0&0&0&0&0&0&0&1
\end{pmatrix}.
\]
For \(j=6,7,8,9\), the functional selecting coordinate \(j\)
is the coefficient of the Petersson projection onto that newform.
Its order modulo the column lattice is the least common multiple of
the denominators of column \(j\) in the inverse Hermite matrix.
These orders are all \(32\). This proves the congruence-number
assertions; with the modular degrees it gives discrepancies
\(3,2,3,2\) at \(2\).
\end{proof}

\paragraph{AI assistance and reproducibility.}
Gemini 4 Neon was used to develop the main steps of the proofs.
OpenAI Codex was used to refine the twisting arguments, review and
edit the manuscript, and implement and run the exact integer
calculation at level~\(128\). The companion script
\texttt{verify\_ars\_level128.py} reproduces that calculation using
Python and SymPy. The proofs have not been formally verified.

\end{document}